\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={How many test labels certify an accuracy leader?},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Label audits and hypergraph covers]{How many test labels certify an accuracy leader?}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For multiclass comparisons with at most $b$ corrections across strata, we give a polynomial-time factor $b$ approximation for the cheapest audit certifying a strict accuracy lead. Under the Unique Games Conjecture the factor cannot be improved for any fixed $b\ge2$, even for a perfect binary leader with all rivals making $2b-1$ errors. The lower bound uses disjoint copies with a common set of anchor examples.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & An error-budget approximation with no list of hyperedges & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & Matching conditional hardness with a common rival margin & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & A simultaneous certificate for multiclass predictions with regional budgets & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Hardness with perfect accuracy and three disagreements per rival & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
Test-set errors can change model rankings \cite{n}. Alongside efficient estimation \cite{k}, consider a deterministic question. Which labels, if confirmed, certify the winner? When two errors are possible and every rival loses by three points, this problem already contains vertex cover.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\name in {0/u,3/v,6/w}{
 \node[tag] (\name) at (\x,2){$\name$};}
\node[tag] (r) at (3,3.3){anchor};
\node[tag] (a) at(1.5,0){rival $uv$};
\node[tag] (b) at(4.5,0){rival $vw$};
\draw[cool] (u)--(a)--(v)--(b)--(w);
\draw[rust,thick,dashed](r)--(a) (r)--(b);
\node[right,align=left] at(7,1.6){lead $3$\\one flip costs $2$\\two checks per rival};
\end{tikzpicture}
\caption{The three disagreements of each rival are its incident labels. Verifying the common anchor leaves one endpoint to verify on each edge. Here the middle label completes both certificates.}\label{fig:key}
\end{figure}
\endgroup
\section{Counting possible damage}
On $N$ examples with provisional labels each classifier makes one prediction. The leader beats each rival $j$ by $m_j>0$ correct answers. Given a set $A$ of verified and unchanged labels, call it sufficient if the leader remains strictly ahead under every admissible correction outside $A$. The strata partition the examples and stratum $s$ allows up to $b_s$ corrected labels.

Within stratum $s$, among unverified disagreements with rival $j$, let $u_{sj}$ count those on which the leader alone is correct, and $v_{sj}$ those on which neither is correct. Assume every alternative class is available as a correction.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
The audit is sufficient precisely when, for every rival,
\[
 \sum_s\left[\min(b_s,u_{sj})+\min(b_s,u_{sj}+v_{sj})\right]<m_j .
\]
For binary labels in one stratum, each rival with $2b\ge m_j$ requires verification of at least $U_j-\lfloor(m_j-1)/2\rfloor$ of its $U_j$ original leader-correct disagreements. The remaining rivals impose no restriction.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
At a disagreement, switching truth to the rival's answer changes a gap contribution of $1$ or $0$ to $-1$. These decreases of two and one are maximal. No decrease is possible on an agreement or where the rival is already correct. Spend each budget first on the decreases of two. The sum in the display is precisely this maximum loss. One rival tying is enough to defeat a certificate, so no compatibility across different maximizing corrections is required. In the binary case $v_{sj}=0$, giving the stated integer threshold.
\end{proof}

\section{The cost of a certificate}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
In the binary one-stratum case with budget two, a perfect leader and precisely three disagreements per rival, deciding if an audit of a given size suffices for some choice of inspected labels is NP-complete. For fixed numbers of rivals and strata the minimum can be computed in polynomial time, also for nonnegative rational inspection costs.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Given a simple graph with at least one edge and no isolated vertices, make one example per vertex and one common anchor. Give every example label zero and let the leader predict zero. For edge $uv$ its rival predicts one precisely at $u,v$ and the anchor. By Theorem A at least two of each triple must be checked.

With the anchor checked, the remaining minimum is precisely the vertex cover number $\tau$. Without it every vertex must be checked. Since $\tau\le |V|-1$, the optimum is $1+\tau$. This reduces vertex cover \cite{g}. Membership in NP follows from Theorem A.

With $J$ rivals, classify each example in each stratum by its vector of possible gap decreases in $\{0,1,2\}^J$. Only the number inspected per type matters. For any given number choose the cheapest members. With $S$ strata at most $(N+1)^{S3^J}$ count vectors need testing, each by the displayed inequalities.
\end{proof}

On the path in Figure~\ref{fig:key} two inspections suffice, whereas auditing the two rival comparisons separately could cost four. If an inspection instead finds an error, recompute the margins using the corrected label, count it against its stratum budget, and protect that example. The same argument gives the residual certificate whenever a strict leader exists.\begin{proposition}\label{prop:extra}
Let a set cover instance have maximum element frequency $d\ge1$ and no uncovered element. There is a perfect-leader binary audit instance whose optimum is $d-1$ plus the minimum cover size.
\end{proposition}
\begin{proof}\phantomsection\label{pf:prop:extra}
Use one label per set and $d-1$ anchors. Force each anchor by a rival disagreeing there alone. For an element of frequency $f$ make a rival disagree on its $f$ incident sets and the first $f-1$ anchors. Allow all unchecked labels to change. The lead is $2f-1$, requiring $f$ checks, of which the forced anchors provide precisely $f-1$. The other checks are precisely a cover.
\end{proof}

\section{Approximating a shared inspection set}
Consider one stratum, binary predictions, nonnegative rational costs and a single budget $b\ge1$. Put $q_j=\lfloor(m_j-1)/2\rfloor$ and let $D_j$ be the set of leader-correct disagreements with rival $j$. Theorem A says that when $q_j<b$ every $(q_j+1)$-subset of $D_j$ must be hit. The resulting hypergraph can have exponentially many edges.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
For arbitrary multiclass comparisons, nonnegative rational inspection costs and stratum budgets summing to $b\ge1$, there is a polynomial-time factor $b$ approximation for the minimum cost. It uses at most $N$ generated hyperedges and also works when the budgets are part of the input.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Take all zero-cost labels. While Theorem A detects an unprotected comparison, choose a violating correction by taking the largest available decreases within each stratum. The changed positions form an edge of size at most $b$ that every certificate must meet. Indeed an audit missing all of them still allows this correction. In the binary one-stratum case only $q_j+1$ unchecked members of $D_j$ are needed. Subtract the smallest remaining cost on this edge from all its members, recording the subtraction as the edge price. Take every newly zero-cost label. Each step takes at least one label and the search only scans the disagreement lists.

No label accumulates more price than its original cost and every taken label accumulates its full cost. Any certificate pays at least the sum of prices because it hits every generated edge. The constructed certificate costs at most $b$ times this sum because a price is charged to at most $b$ labels. This is the bounded-rank covering argument implemented directly on the disagreements.
\end{proof}

\section{A margin-preserving hardness transfer}
The earlier forced-anchor reduction uses rivals of different strengths. Sharing the anchors across disjoint copies removes the need for special rivals and makes their cost negligible.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
For every fixed $b\ge2$, an approximation with factor $\rho$ for perfect-leader instances with unit costs, budget $b$ and every rival at margin $2b-1$ gives a $(\rho+\epsilon)$-approximation for minimum vertex cover in $b$-uniform hypergraphs for every fixed $\epsilon>0$. Thus under the Unique Games Conjecture no factor $b-\epsilon$ is possible. For $b\ge3$, a factor $b-1-\epsilon$ is NP-hard.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Take a nonempty $b$-uniform hypergraph of vertex cover number $\tau$ and $s$ disjoint copies. Give every vertex a binary example and add just one shared set of $b-1$ anchor examples. The leader is perfect. For every copied edge introduce a rival wrong on its $b$ vertices and all anchors, and correct elsewhere.

A certificate must inspect at least $b$ of the $2b-1$ disagreements of every rival. Hence the nonanchor portion in each copy hits every edge there. Conversely all anchors and an optimal cover of each copy suffice. Thus the optimum lies between $s\tau$ and $s\tau+b-1$. An approximation gives, on taking the cheapest nonanchor copy, a cover of size at most
\[
 \rho\tau+\rho(b-1)/s.
\]
Choose $s>\rho(b-1)/\epsilon$ and use $\tau\ge1$. The final assertions follow from the hypergraph vertex cover theorems of Khot and Regev \cite{kr} and Dinur, Guruswami, Khot and Regev \cite{dg}, taking the transfer error smaller than the claimed improvement.
\end{proof}

This also quantifies the price of the common anchor in Figure~\ref{fig:key}. For $b=2$ any fixed improvement on factor two transfers to ordinary vertex cover even with no single-error rivals.
\Needspace{6\baselineskip}\section{Questions}
Without the Unique Games Conjecture, what is the best possible approximation factor even with unit costs and a single common margin? How large is the worst gap between adaptive inspection and a fixed inspection order for identifying the corrected winner or a tie on every admissible truth?
\section*{The fraction of labels saved by local inspection rules}
Keep the perfect leader and common margin of Theorem~\ref{thm:D}.
With budget $b\ge2$ and $r=2b-1$, Theorem~\ref{thm:A} permits at
most $b-1$ unchecked labels in each disagreement set. Consider a
uniform simple $d$-regular $r$-uniform hypergraph of these sets on $n$
labels. Each rival forbids a whole family of overlapping $b$-tuples.
This clustering distinguishes the model from the sparse independent
edge model of Dhawan and Wang (arXiv:2404.03842).

Write $U_{n,d}$ for the largest fraction that can be left unchecked.
On the infinite incidence tree with label degree $d$ and rival degree
$r$, mark all vertices independently and uniformly on $[0,1]$.
Let $L_d$ be the supremum probability of leaving a given label
unchecked over isomorphism-invariant rules using a finite radius
around each label and satisfying every rival constraint almost surely.
The radius may depend on $d$. Put
\[
 D=d\binom{r-1}{b-1},\qquad
 \rho_d=\left(\frac{\log D}{(b-1)D}\right)^{1/(b-1)}.
\]

\begin{slateconjecture}
For fixed $b$, as $n$ tends to infinity through admissible sizes and
then $d$ tends to infinity,
\[
 (U_{n,d}/\rho_d,L_d/\rho_d)
 \ \longrightarrow\ (b^{1/(b-1)},1)
 \qquad\text{in probability}.
\]
\end{slateconjecture}

\begin{slatequestion}
Can a randomized polynomial-time algorithm using the full incidence
graph leave at least $(1+\delta)\rho_d n$ labels unchecked with
probability tending to one in the same limits for some $\delta>0$
depending only on $b$, while always returning a valid certificate?
\end{slatequestion}

\begin{slatequestion}
Let $u_d(g)$ be the infimum of the optimal unchecked fraction over
finite $d$-regular instances in this model with incidence girth at
least $g$. Does $\lim_{d\to\infty}\lim_{g\to\infty}u_d(g)/\rho_d$
equal $b^{1/(b-1)}$, or can large girth coexist with a strictly
smaller asymptotic saving?
\end{slatequestion}

\end{document}